\documentclass[12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{mathpazo}
\usepackage{avant}
\usepackage{amssymb}
\usepackage{tikz-cd}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Topological K-theory of cohesive modules},
            pdfauthor={Qingyun Zeng}}

\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\newtheorem{defn}[thm]{Definition}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\delb}{\overline{\partial}}
\newcommand{\CC}{{\mathsf C}}
\newcommand{\CT}{{\mathcal T}}
\newcommand{\CP}{{\mathbb P}}
\newcommand{\CF}{{\mathcal F}}
\newcommand{\CO}{{\mathcal O}}
\newcommand{\D}{{\mathcal D}}
\newcommand{\Z}{{\mathbb Z}}
\newcommand{\C}{{\mathbb C}}
\newcommand{\EE}{{\mathbb E}}
\newcommand{\po}{\mathcal{P}}
\newcommand{\g}{\mathfrak{g}}
\newcommand{\irr}{\operatorname{Irr}}
\newcommand{\CE}{\operatorname{CE}}
\newcommand{\Mod}{\mathsf{Mod}}
\newcommand{\ho}{\mathsf{Ho}}
\newcommand{\perf}{\mathsf{Perf}}
\newcommand{\dr}{\mathsf{dR}}
\newcommand{\rep}{\mathsf{Rep}}
\newcommand{\ku}{\mathsf{ku}}
\newcommand{\bt}{\bullet}
\newcommand{\coh}{\operatorname{coh}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\HOM}{\underline{\operatorname{Hom}}}
\newcommand{\map}{\operatorname{Map}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\id}{\operatorname{Id}}
\newcommand{\Ktop}{K^{\mathrm{top}}}
\newcommand{\Kst}{K^{\mathrm{st}}}
\newcommand{\Knc}{K^{\mathrm{nc}}}
\newcommand{\Kalg}{K^{\mathrm{alg}}}

\begin{document}

\title{Topological $K$-theory of cohesive modules}
\author{Qingyun Zeng}
\date{December 20, 2026, revised December 22, 2026}
\thanks{OpenAI Codex assisted with the proofs and drafted the manuscript.
Xean coordinated an independent reconstruction of the proofs by AI agents.
The \href{https://github.com/andyzengmath/math-research-lean-formalization/tree/4979ba44bf202311ab94421aa4bc8bad7679c3c5/dgc-ktheory}{Lean~4 formalization on GitHub}
verifies the Morita equivalence of Proposition~\ref{prop:retract} and the
equivalence of ordinary localizations in the proof of
Theorem~\ref{thm:second-kind}. For $A^0=\C$ and $\dim_\C A^1<\infty$,
it also verifies $K_0(\CF_A)\cong K_0(\ho\po_A)$ in
Theorem~\ref{thm:flat} and both maps on ordinary $K_0$ in
Example~\ref{ex:idempotent}.}

\begin{abstract}
We study the topological $K$-theory of the dg category of cohesive
modules over a differential graded algebra $A$. We relate it to the
compact objects in the derived category of the second kind of $A$.
When $A^0$ is finite dimensional and semisimple, we obtain one copy
of periodic complex $K$-theory for each simple flat connection.
We give an example of a three-dimensional dga quasi-isomorphic to
$\C$ for which the group in degree zero is $\Z^2$. Finally, we
compute the theory for the de Rham algebra of a closed connected
manifold and the Dolbeault algebra of a smooth projective variety.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

Let us consider the line bundle $\CO_{\CP^1}(1)$ on the complex
projective line. Its holomorphic structure gives a flat
$(0,1)$-connection. If we regard the same bundle as a smooth complex
line bundle on $S^2$, can we equip it with a flat connection in the
usual sense? Since $S^2$ is simply connected, parallel transport would
give a global trivialization, whereas the first Chern number of the
bundle is one.

In both cases the algebra of functions is $C^\infty(S^2;\C)$.
In the first case we use the Dolbeault complex of forms and in the
second case we use the de Rham complex. For either choice, we can
replace a vector bundle by a bounded complex of vector bundles and
a connection by a $\Z$-connection. This leads to the dg category of
{\it cohesive modules} introduced by Block \cite{Blo05}. We would like
to know how much of the difference between the two geometries we
can recover from the topological $K$-theory of this dg category.

Let $A=(A^\bt,d)$ be a unital associative differential graded algebra
(dga) over $\C$, concentrated in nonnegative degrees. We put $R=A^0$
and denote the dg category of cohesive modules over $A$ by
$\Mod^{\coh}_A$, or $\po_A$ in the notation of \cite{Blo05}.
Throughout this paper we use the topological $K$-theory of complex
dg categories defined by Blanc \cite{Bla16}. In particular, for a
dga $B$ we write $\Ktop(B)=\Ktop(\perf(B))$.

There are two natural maps
\begin{equation}\label{eq:comparison}
    \Ktop(A) \xrightarrow{u} \Ktop(\po_A)
             \xrightarrow{q} \Ktop(R).
\end{equation}
The first is induced by the regular module with its differential.
The second assigns to a cohesive module its underlying complex of
$R$-modules. Their composition is induced by the projection $A\to R$.
If $A$ is concentrated in degree zero, a cohesive module is simply a
bounded complex of finitely generated projective modules, and both
maps are equivalences.

One may ask whether either of the maps in \eqref{eq:comparison} is
an isomorphism on $\pi_0$ for an arbitrary dga. Consider the
associative graded algebra
\[
    A=\C[x]/(x^3),\qquad |x|=1,\qquad dx=-x^2.
\]
This is a truncation of the dga in \cite[Example~2.2]{CHL21}.
The augmentation $A\to\C$ is a quasi-isomorphism. On a
one-dimensional vector space the equation for a flat connection
$\lambda x$ is $\lambda^2=\lambda$. We will see in
Example~\ref{ex:idempotent} that the two solutions give a basis
of $\Ktop_0(\po_A)$. In this basis \eqref{eq:comparison} becomes
\[
    \Z \xrightarrow{\,n\mapsto(n,0)\,} \Z^2
       \xrightarrow{\,(a,b)\mapsto a+b\,} \Z
\]
in degree zero. Thus two quasi-isomorphic dga's can give different
topological $K$-groups of cohesive modules.

\subsection{Summary of results}

In order to describe $\Ktop(\po_A)$ in terms of $A$, we first
consider all the differentials on a finitely generated graded free
$A$-module which satisfy the Leibniz rule. These are the finitely
generated twisted modules of \cite{CHL21}. They determine a class
of weak equivalences on dg $A$-modules by applying the Hom complexes
out of each of them. Denote the resulting compactly generated derived
category of the second kind by $\D_c^{\mathrm{II}}(A)$, following
Guan and Lazarev \cite{GL21}. A superscript $\omega$ denotes the
full subcategory of compact objects.

\begin{theorem}\label{thm:second-kind}
There is an equivalence of spectra
\[
    \Ktop(\po_A) \simeq
    \Ktop\bigl(\D_c^{\mathrm{II}}(A)^\omega\bigr).
\]
Under this equivalence the map $u$ is induced by the free module
of rank one with differential $d$.
\end{theorem}

This is a consequence of the retract construction in
\cite[Proposition~3.2]{CHL21} and the description of compact objects
in \cite[Remark~3.11]{GL21} and \cite[Theorem~3.12]{GHLR26}.
We give the argument at the level of dg categories in
Section~\ref{sec:twists}.

To compute the spectrum, let $\CF_A$ be the ordinary category of
cohesive modules concentrated in coefficient degree zero, with
horizontal maps. An object of $\CF_A$ is a finitely generated
projective right $R$-module $V$ with a flat connection
$\nabla\colon V\to V\otimes_R A^1$.

\begin{theorem}\label{thm:flat}
Suppose that $R$ is a finite-dimensional semisimple $\C$-algebra.
Then $\CF_A$ is an abelian category of finite length. Let $I_A$ be
a set of representatives of its simple objects. The functors from
$\perf(\C)$ to $\po_A$ given by $W\mapsto W\otimes_\C S$, for
$S\in I_A$, induce an equivalence
\[
    \bigvee_{S\in I_A} KU \xrightarrow{\ \simeq\ } \Ktop(\po_A).
\]
In particular, there are isomorphisms
\[
    K_0(\CF_A) \xrightarrow{\ \sim\ } K_0(\ho\po_A)
               \xrightarrow{\ \sim\ } \Ktop_0(\po_A)
               \cong \bigoplus_{S\in I_A}\Z[S].
\]
\end{theorem}

Here $KU$ denotes the periodic complex $K$-theory spectrum.
The relations defining $K_0(\CF_A)$ come from all short exact
sequences. For $R=\C$ the map $u$ includes the summand corresponding
to the trivial connection, and $q$ takes a flat connection to the
dimension of its underlying vector space. Thus either comparison
is an equivalence precisely when every finite-dimensional flat
connection has a filtration with trivial one-dimensional quotients.

The hypothesis on $R$ in Theorem~\ref{thm:flat} allows us to form
the truncations of a cohesive module using its coefficient complex.
For the de Rham algebra the same construction works for a geometric
reason. The differentials of the coefficient complex are parallel
bundle maps. Hence their ranks are locally constant.

\begin{theorem}\label{thm:geometry}
Let $M$ be a closed connected smooth manifold with base point $p$,
and let $X$ be a smooth projective complex variety. Put
\[
    A_{\dr}(M)=(\Omega^\bt(M;\C),d),\qquad
    A_{\delb}(X)=(\Omega^{0,\bt}(X^{\mathrm{an}}),\delb).
\]
Then there are equivalences
\begin{align*}
    \Ktop(\po_{A_{\dr}(M)}) &\simeq
        \bigvee_{[V]\in\irr_\C^{\mathrm{fd}}(\pi_1(M,p))} KU,\\
    \Ktop(\po_{A_{\delb}(X)}) &\simeq
        F(\Sigma^\infty X^{\mathrm{an}}_+,KU).
\end{align*}
Here the first wedge is indexed by the isomorphism classes of
finite-dimensional irreducible complex representations, and $F$
denotes the function spectrum.
\end{theorem}

For $M=S^2$ and $X=\CP^1$, the groups in degree zero are $\Z$ and
$\Z^2$, respectively. More generally, the Dolbeault calculation gives
an isomorphism
\[
    \Ktop_0(\po_{A_{\delb}(X)})
       \cong KU^0(X^{\mathrm{an}})
       \cong \Kalg_0\bigl(C^\infty(X^{\mathrm{an}};\C)\bigr).
\]
The last group is the usual Grothendieck group of finitely generated
projective modules. We explain its relation to the question posed
in \eqref{eq:comparison} in Section~\ref{sec:geometry}.

\subsection{Organization of the paper}

In Section~\ref{sec:twists} we recall the definition of a cohesive
module and prove Theorem~\ref{thm:second-kind}. In
Section~\ref{sec:devissage} we give a d\'evissage argument for the
topological $K$-theory of a dg category with a collection of
generators. We apply it to flat connections in Section~\ref{sec:flat}
and describe the relations in terms of $A^1$ and $A^2$ in
Section~\ref{sec:point}. Finally, in Section~\ref{sec:geometry} we
prove Theorem~\ref{thm:geometry}.

We use cohomological grading and algebraic tensor products. The
curvature of the dga is zero throughout. We allow nonzero forms
of arbitrarily high degree. For references with an arXiv version
listed below, we use the numbering of that version.

\section{Cohesive modules and twisted modules}\label{sec:twists}

\subsection{Cohesive modules}

We recall the definitions of \cite[Sections~2.2--2.4]{Blo05}.
Let $E^\bt$ be a graded right $R$-module. We give
$E^\bt\otimes_R A^\bt$ the total grading, and write $e\omega$
for $e\otimes\omega$.

\begin{defn}\label{def:cohesive}
A {\it $\Z$-connection} on $E^\bt$ is a $\C$-linear map
\[
    \EE\colon E^\bt\otimes_R A^\bt \longrightarrow
              E^\bt\otimes_R A^\bt
\]
of total degree one satisfying the graded Leibniz rule
\[
    \EE(e\omega)=\EE(e)\omega+(-1)^{|e|}e\,d\omega.
\]
We call $\EE$ {\it flat} if $\EE\circ\EE=0$. A {\it cohesive
module} over $A$ is a pair $E=(E^\bt,\EE)$, where $E^\bt$ is
bounded in both directions, each $E^i$ is a finitely generated
projective right $R$-module and $\EE$ is a flat $\Z$-connection.
\end{defn}

A $\Z$-connection is determined by its restriction to $E^\bt$.
According to the form degree we can write
\[
    \EE=\EE^0+\EE^1+\EE^2+\cdots,\qquad
    \EE^r\colon E^i\longrightarrow E^{i+1-r}\otimes_R A^r.
\]
Here $\EE^r$ denotes the $r$-form component. For $r\ne 1$ this
component is $R$-linear. The Leibniz rule applied to $a\in R$
shows that $(-1)^i\EE^1$ is a connection on $E^i$. We call
$(E^\bt,\EE^0)$ the {\it coefficient complex} of $E$, since the
form degree zero part of the flatness equation gives
$\EE^0\circ\EE^0=0$.

For two cohesive modules $E_1$ and $E_2$, we put
\[
    \HOM^j_{\po_A}(E_1,E_2)=
    \HOM^j_{A^\bt}(E_1^\bt\otimes_R A^\bt,E_2^\bt\otimes_R A^\bt).
\]
Thus a homogeneous morphism $\phi$ satisfies
$\phi(e\omega)=\phi(e)\omega$. Its differential is given by
\[
    d_{\HOM}\phi=\EE_2\circ\phi-(-1)^{|\phi|}\phi\circ\EE_1.
\]
In particular, if $\phi$ has degree $j$, we can write its
restriction to $E_1^i$ as the sum of maps
$\phi^r\colon E_1^i\to E_2^{i+j-r}\otimes_R A^r$.

The shifts and mapping cones make $\po_A$ a pretriangulated dg
category \cite[Proposition~2.4.1]{Blo05}. We write
$\ho\po_A=H^0(\po_A)$. Our convention is
$E[1]^i=E^{i+1}$ with $\Z$-connection $-\EE$.
For a closed morphism $\phi\colon E_1\to E_2$ of degree zero the
mapping cone is $E_2^\bt\oplus E_1^\bt[1]$ with $\Z$-connection
\[
    \begin{pmatrix}
        \EE_2 & \phi\\
        0 & -\EE_1
    \end{pmatrix}.
\]

\subsection{The two comparison maps}

Consider $R$ as a graded module concentrated in degree zero. Since
$R\otimes_R A^\bt=A^\bt$, the differential $d$ gives a flat
$\Z$-connection on $R$. By left multiplication we have an
isomorphism of dga's
\[
    A \xrightarrow{\ \sim\ }
    \HOM_{\po_A}\bigl((R,d),(R,d)\bigr),\qquad
    a\longmapsto (\omega\mapsto a\omega).
\]
In fact the commutator of $d$ with left multiplication by $a$ is
left multiplication by $da$. Viewing $A$ as a dg category with
one object gives a dg functor $A\to\po_A$.

On the other hand, taking the form degree zero part gives a dg
functor
\[
    \po_A \longrightarrow \perf(R),\qquad
    (E^\bt,\EE)\longmapsto (E^\bt,\EE^0),\quad
    \phi\longmapsto\phi^0.
\]
Indeed the form degree zero component of a composition is the
composition of the corresponding components. The same computation
applies to $d_{\HOM}$. Here we use the dg category of bounded
complexes of finitely generated projective $R$-modules as a model
for $\perf(R)$. The two functors induce $u$ and $q$ in
\eqref{eq:comparison}. Their composite takes the unique object to
$R$ and acts on its endomorphisms by $A\to A^0$.

\subsection{Twisted modules}

For a finite-dimensional graded $\C$-vector space $V^\bt$,
the canonical differential on $V^\bt\otimes_\C A^\bt$ is
\[
    d_V(v\omega)=(-1)^{|v|}v\,d\omega.
\]
Any other operator of degree one satisfying the same Leibniz rule
differs from $d_V$ by a right $A^\bt$-linear map $\alpha$.

\begin{defn}\label{def:twists}
A {\it finitely generated twisted module} over $A$ is a dg module
$(V^\bt\otimes_\C A^\bt,d_V+\alpha)$ as above, where
\[
    d_V\alpha+\alpha d_V+\alpha^2=0.
\]
We denote the full dg category of these modules by $\CT_A$.
\end{defn}

In particular, we allow arbitrary diagonal entries in the matrix
of $\alpha$ subject to the above equation. Taking the coefficient
module to be $V^\bt\otimes_\C R$ gives a fully faithful inclusion
$\CT_A\to\po_A$. Recall that a dg functor is a {\it Morita
equivalence} if it induces an equivalence on the derived categories of
dg modules, or equivalently on their perfect objects
\cite[Section~4.6]{Kel06}.

\begin{prop}\label{prop:retract}
The inclusion $\CT_A\to\po_A$ is a Morita equivalence.
\end{prop}

\begin{proof}
By \cite[Proposition~3.2]{CHL21}, every cohesive module is a
retract of a finitely generated twisted module. Let us give a
matrix description of this construction.

Write $P=(E^\bt\otimes_R A^\bt,\EE)$ and denote its underlying
graded module by $P^\#$. Choose a bounded graded complement $Q^\bt$
to $E^\bt$ over $R$ so that $E^\bt\oplus Q^\bt$ is graded free
of finite rank. Put $L=Q^\bt\otimes_R A^\bt$. On the graded free
module $P^\#\oplus L$ choose the connection $d_V$ given by a
homogeneous basis. Its restriction to $L$ followed by projection
onto $L$ is a Leibniz operator $\nabla$. Its square $\nabla^2$
is $A^\bt$-linear.

On $L\oplus L[1]$ consider the operator
\[
    H=\begin{pmatrix}
        \nabla & 1\\
        -\nabla^2 & -\nabla
    \end{pmatrix}.
\]
The shift makes each entry of total degree one. The sign in the
second diagonal entry gives the Leibniz rule on $L[1]$, and direct
multiplication gives $H^2=0$. Thus
\[
    P\oplus P[1]\oplus (L\oplus L[1],H)
\]
is a finitely generated twisted module containing $P$ as a dg
summand. Consequently the representables from $\CT_A$ generate
$\perf(\po_A)$ under shifts, cones and retracts. Full faithfulness
now gives the assertion.
\end{proof}

\begin{rem}
If $A$ is flat over $A^0$, then $\po_A$ is quasi-equivalent to the
dg category of perfect twisted modules
\cite[Corollary~3.4]{CHL21}. In Proposition~\ref{prop:retract}
it suffices to split the complement over $R$ before extending scalars.
\end{rem}

\subsection{The derived category of the second kind}

For a dg $A$-module $M$ and $T\in\CT_A$, let $\HOM_A(T,M)$ denote
the ordinary complex of graded $A^\bt$-linear maps with the
commutator differential. We use the compactly generated derived
category of the second kind of Guan and Lazarev
\cite[Theorems~3.7 and~4.6]{GL21}. More precisely,
$\D_c^{\mathrm{II}}(A)$ denotes the enhanced localization of the
category of dg right $A$-modules at closed degree zero maps
$f\colon M\to M'$ such that
\begin{equation}\label{eq:weak}
    \HOM_A(T,M) \xrightarrow{\HOM_A(T,f)} \HOM_A(T,M')
\end{equation}
is a quasi-isomorphism for every $T\in\CT_A$.
We always take small models for categories of compact objects.

The compact objects in this category are described in
\cite[Remark~3.11]{GL21} and \cite[Definition~3.11 and
Theorem~3.12]{GHLR26}. For the application to topological
$K$-theory, we give explicitly the functors which compare the
enhancements.

\begin{proof}[Proof of Theorem~\ref{thm:second-kind}]
Let $U$ be the left $\CT_A$, right $A$ bimodule which assigns to
$T$ the dg module $T$ itself. We have a dg adjunction between right
dg modules over $\CT_A$ and over $A$, given by
\[
    \Psi(N)=N\otimes_{\CT_A}U,\qquad
    \Phi(M)(T)=\HOM_A(T,M),\qquad \Psi\dashv\Phi.
\]
We claim that the unit $N\to\Phi\Psi(N)$ is an isomorphism.
In fact, for each $T\in\CT_A$ we have
\begin{align*}
    \HOM_A(T,N\otimes_{\CT_A}U)
       &\cong \int^{S\in\CT_A}
               N(S)\otimes_\C\HOM_A(T,S)\\
       &\cong N(T).
\end{align*}
To see the first isomorphism, write the tensor product over $\CT_A$
as a coend. Since $T^\#$ is graded free of finite rank, taking
graded Hom out of $T^\#$ commutes with direct sums, tensoring by
graded vector spaces and the cokernel defining the coend.
The resulting evaluation maps commute with the differentials.
The second isomorphism is the enriched co-Yoneda lemma. Under these
identifications the unit sends $n\in N(T)$ to the map
$t\mapsto n\otimes t$.

It follows that $\Psi$ carries objectwise quasi-isomorphisms to
the weak equivalences of \eqref{eq:weak}. By the triangle identity,
applying $\Phi$ to the counit $\Psi\Phi(M)\to M$ gives an
isomorphism. Hence the counit is a weak equivalence as well.
The two dg functors and their natural transformations therefore give
inverse equivalences after localization,
\[
    \D(\CT_A)\simeq\D_c^{\mathrm{II}}(A).
\]
Here $\D(\CT_A)$ denotes the usual derived category of dg modules
over $\CT_A$ with its enhancement. Its compact objects are the
perfect modules \cite[Corollary~3.7]{Kel06}, and $\Psi$ takes the
representable module of $T$ to $T$. In particular this holds for
$T=(A^\bt,d)$.

By Morita invariance \cite[Proposition~4.15]{Bla16} and
Proposition~\ref{prop:retract} we obtain
\[
    \Ktop(\po_A)\simeq\Ktop(\CT_A)
       \simeq \Ktop\bigl(\D_c^{\mathrm{II}}(A)^\omega\bigr).
\]
The identification of the regular module gives the assertion
about $u$.
\end{proof}

\section{Topological \texorpdfstring{$K$}{K}-theory and d\'evissage}\label{sec:devissage}

\subsection{Topological realization}

For a small $\C$-linear dg category $\CC$ we denote by $\Knc(\CC)$
the nonconnective algebraic $K$-theory of its perfect modules, and
put $\Kalg_0(\CC)=\pi_0\Knc(\CC)$. We will also use the language
of small idempotent complete $\C$-linear stable $\infty$-categories.
For the passage between these descriptions see
\cite[Corollary~5.5]{Coh16}, \cite[Section~2.2]{Bla16} and the
discussion following \cite[Definition~9.6]{BGT13}.

Recall that Blanc associates to $\CC$ the presheaf of spectra on
affine schemes of finite type over $\C$ given by
\[
    \operatorname{Spec}(T)\longmapsto
       \Knc(\CC\otimes_\C^{\mathbf L}T).
\]
The topological realization of this presheaf is the semi-topological
$K$-theory $\Kst(\CC)$. To compute it we may restrict to smooth
affine schemes
\cite[Theorem~3.18, Definition~4.1 and Remark~4.4]{Bla16}.
For $\CC=\C$ one obtains the connective complex $K$-theory spectrum
$\ku$. Let $\beta\in\pi_2\ku$ be the Bott element. By
\cite[Theorems~4.5, 4.6 and Definition~4.13]{Bla16},
\[
    \Ktop(\CC)=\Kst(\CC)[\beta^{-1}],\qquad
    \Ktop(\C)\simeq KU.
\]
We use $\Ktop_j(\CC)=\pi_j\Ktop(\CC)$ for $j\in\Z$.
The comparison $\Knc(\CC)\to\Ktop(\CC)$ of
\cite[Remark~4.14]{Bla16} sends the class of an object to the image
of $1\in\pi_0 KU$ under the map induced by that object.

\subsection{A d\'evissage lemma}

Suppose we have a collection of simple flat connections. Between
two such objects there can be nonzero morphisms in positive degrees.
In order to compute the contribution of these objects to topological
$K$-theory, we will apply the d\'evissage theorem of Burklund and Levy
after each smooth scalar extension. For general results on
d\'evissage after topological realization and the case of a
finite-length heart, see \cite[Corollaries~3.4 and~3.5]{Wei26}.

\begin{lem}\label{lem:scalar}
Let $B$ be a nonnegatively graded dga over $\C$ and let
$k=\C^m$ for a positive integer $m$. Suppose a unital map of dga's
$k\to B$ induces an isomorphism $k\cong H^0(B)$. Then the induced
maps
\[
    \Knc(k)\longrightarrow\Knc(B),\qquad
    \Ktop(k)\longrightarrow\Ktop(B)
\]
are equivalences.
\end{lem}

\begin{proof}
Let $T$ be a smooth commutative $\C$-algebra of finite type and put
\[
    D=k\otimes_\C T,\qquad B_T=B\otimes_\C T.
\]
We will show that extension of scalars
\[
    F\colon\perf(D)\longrightarrow\perf(B_T),\qquad
    N\longmapsto N\otimes_D^{\mathbf L} B_T
\]
induces an equivalence on nonconnective algebraic $K$-theory.
The assertion for the empty affine scheme is immediate. Otherwise
$D=T^m$ is a regular noetherian ring of finite global dimension.
Hence the standard $t$-structure restricts to a bounded
$t$-structure on $\perf(D)$ with noetherian heart the category of
finitely generated right $D$-modules.

Since $F(D)=B_T$, the image of $F$ generates $\perf(B_T)$ as a
thick subcategory. We check full faithfulness on the heart.
Write $\operatorname{Res}$ for restriction of scalars on the
derived categories of modules. If $N$ belongs to the heart, the
unit of the adjunction is
\begin{equation}\label{eq:unit}
    N\longrightarrow\operatorname{Res}F(N)
                  \simeq N\otimes_k^{\mathbf L} B.
\end{equation}
Indeed $B_T=D\otimes_k B$ as a left $D$-module. On the right-hand
side of \eqref{eq:unit} the right action of $k$ is through $B$,
and $T$ acts on $N$. In particular the image of $k$ in $B$ may be
noncentral.

Let $C_N$ be the cofiber of \eqref{eq:unit}. Its underlying complex
is obtained by tensoring $N$ over $k$ with the cofiber of $k\to B$.
Since $k$ is semisimple and $k\cong H^0(B)$, we have
$H^i(C_N)=0$ for $i\leq 0$. For another heart object $M$,
$t$-orthogonality gives
\[
    \Hom_{\ho\D(D)}(M[j],C_N)=0,\qquad j\geq 0.
\]
Consequently the mapping space from $M$ to $C_N$ is contractible.
By adjunction \eqref{eq:unit} induces an equivalence of mapping
spaces
\[
    \map_{\perf(D)}(M,N)\xrightarrow{\ \simeq\ }
    \map_{\perf(B_T)}(F(M),F(N)).
\]
This is precisely the full faithfulness required on the heart.
Positive Ext groups between the images may occur.

By \cite[Theorem~1.3]{BurklundLevy23}, $F$ induces an equivalence
on connective algebraic $K$-theory and $\perf(B_T)$ admits a
bounded $t$-structure. The induced heart is noetherian by
\cite[Lemma~3.12]{BurklundLevy23}. Applying
\cite[Theorem~1.2]{AGH19} to both categories gives the vanishing
of their negative $K$-groups. Thus
\[
    \Knc(k\otimes_\C T)\xrightarrow{\ \simeq\ }
    \Knc(B\otimes_\C T).
\]

Taking $T=\C$ proves the first assertion. As $T$ varies, these maps
are the components of the map of presheaves induced by $k\to B$.
The tensor products compute the derived tensor products over the
field $\C$. Realizing on smooth affine schemes and then inverting
$\beta$ proves the second assertion.
\end{proof}

\subsection{A collection of generators}

The map $k\to B$ which we have in mind is the inclusion of the
diagonal scalars in the endomorphism dga of a finite direct sum.
The following proposition allows an arbitrary set of generators.

\begin{prop}\label{prop:generators}
Let $\CC$ be a small pretriangulated $\C$-linear dg category.
Suppose that a collection of objects $\{S_i\}_{i\in I}$ generates
$\perf(\CC)$ under shifts, cones and retracts. Assume that
$\HOM_\CC(S_i,S_j)$ is concentrated in nonnegative degrees and
\[
    H^0\HOM_\CC(S_i,S_j)=
    \begin{cases}
        \C\,\id_{S_i},& i=j,\\
        0,& i\ne j.
    \end{cases}
\]
Then the functors given by $S_i$ induce an equivalence of spectra
\[
    \bigvee_{i\in I}KU\xrightarrow{\ \simeq\ }\Ktop(\CC).
\]
The classes of the $S_i$ also form a basis of $\Kalg_0(\CC)$.
\end{prop}

\begin{proof}
Let $\CC_I$ be the full dg subcategory on the $S_i$ and let
$\C_I$ be the dg category with object set $I$, endomorphism algebra
$\C$ at each object and zero morphism complexes between distinct
objects. We have a dg functor
\[
    \C_I\longrightarrow\CC_I,\qquad
    i\longmapsto S_i,\quad \lambda\longmapsto\lambda\id_{S_i}.
\]

For a finite nonempty subset $J\subset I$ take the direct sum of
the corresponding objects in the additive hull of each category.
These two sums are generators for the respective perfect categories.
The map of their endomorphism dga's is
\[
    \C^J\longrightarrow
       \End\Bigl(\bigoplus_{j\in J}S_j\Bigr),\qquad
    (\lambda_j)\longmapsto
       \operatorname{diag}(\lambda_j\id_{S_j}).
\]
Here $\End$ denotes the endomorphism dga in the additive hull.
Our assumptions give exactly the hypotheses of
Lemma~\ref{lem:scalar}. By Morita invariance the functor
$\C_J\to\CC_J$ induces equivalences on $\Knc$ and $\Ktop$.
For $J=\varnothing$ both spectra are zero.

The finite full subcategories form a filtered union. It computes
the filtered homotopy colimit, since every finite list of objects
and all the morphism complexes between them occur at a finite
stage and are preserved by the subsequent inclusions. Both theories
commute with filtered homotopy colimits
\cite[Propositions~2.11 and~4.15]{Bla16}. Finally the inclusion
$\CC_I\to\CC$ is a Morita equivalence by the generation hypothesis.
Additivity for a finite collection of scalar categories now gives
the asserted wedge. Applying $\pi_0$ to the algebraic comparison
gives the direct sum of the groups $K_0(\C)=\Z$ indexed by $I$.
\end{proof}

\begin{rem}\label{rem:classes}
Taking $\pi_0$ in Proposition~\ref{prop:generators}, the comparison
$\Kalg_0(\CC)\to\Ktop_0(\CC)$ is an isomorphism. On each summand
it is the map $\Z\to\Z$ sending the class of the line to $1$.
In particular, every degree zero class has finite support in $I$.
\end{rem}

\section{Flat connections and the coefficient complex}\label{sec:flat}

We now return to a cohesive module $E=(E^\bt,\EE)$ over $A$.
We would like to express $E$ in terms of the cohomology of its
coefficient complex. There are two points to consider. The
cohomology modules have to be projective over $R$, and the
truncations have to be compatible with the higher components
of the $\Z$-connection.

\subsection{Homotopy equivalences and exact sequences}

We first recall a criterion of Block. We include the proof in
order to explain the role of boundedness in the coefficient
degree.

\begin{lem}[\cite{Blo05}, Proposition~2.5.2]\label{lem:homotopy}
A closed morphism $\phi\colon E_1\to E_2$ of degree zero in
$\po_A$ is a homotopy equivalence if and only if
$\phi^0\colon(E_1^\bt,\EE_1^0)\to(E_2^\bt,\EE_2^0)$ is a
quasi-isomorphism.
\end{lem}

\begin{proof}
Taking the form degree zero component preserves homotopies.
Conversely, if $\phi^0$ is a quasi-isomorphism, the coefficient
complex of the cone $(C^\bt,\mathbb D)$ of $\phi$ is a bounded
acyclic complex of projective modules. It is contractible, as one
sees by splitting off the last nonzero term and proceeding by
induction.

Let $h$ be a contracting homotopy of the coefficient complex and
extend it right $A^\bt$-linearly. Then
\[
    \mathbb D h+h\mathbb D=1+N,
\]
where $N$ is right $A^\bt$-linear of total degree zero and has
positive form degree. Thus $N$ strictly lowers coefficient degree.
Since $C^\bt$ is bounded, $N$ is nilpotent. The operator $1+N$
commutes with $\mathbb D$, so that $h(1+N)^{-1}$ is a contracting
homotopy of the cone. Hence $\phi$ is a homotopy equivalence.
\end{proof}

\begin{cor}\label{cor:exact}
Let $i\colon E'\to E$ and $p\colon E\to E''$ be closed morphisms
of degree zero in $\po_A$ with $pi=0$. If the sequence
\[
    0\longrightarrow (E')^\bt\xrightarrow{i^0} E^\bt
      \xrightarrow{p^0}(E'')^\bt\longrightarrow 0
\]
is split exact as a sequence of graded $R$-modules, then
$E'\xrightarrow{i} E\xrightarrow{p} E''$ extends to a
distinguished triangle in $\ho\po_A$.
\end{cor}

\begin{proof}
The equality $pi=0$ implies that $(p,0)\colon
\operatorname{Cone}(i)\to E''$ is closed. On coefficient complexes
it is the usual quasi-isomorphism from the cone of an inclusion to
the quotient. Apply Lemma~\ref{lem:homotopy}.
\end{proof}

\subsection{Truncations of a cohesive module}

Put $\delta=\EE^0$ and $\nabla^i=(-1)^i\EE^1|_{E^i}$. For
$n\in\Z$ we write
\[
    Z^n=\ker(\delta\colon E^n\to E^{n+1}),\qquad
    B^n=\im(\delta\colon E^{n-1}\to E^n),\qquad
    H^n=Z^n/B^n.
\]
The form degree one part of the equation $\EE\circ\EE=0$ gives
$\delta\EE^1+\EE^1\delta=0$. Taking the signs into account we get
\begin{equation}\label{eq:horizontal}
    (\delta\otimes 1)\nabla^i=\nabla^{i+1}\delta.
\end{equation}
The connections $\nabla^i$ can have nonzero curvature. Under the
splitting hypotheses below they induce flat connections on
cohomology.

\begin{prop}\label{prop:truncation}
Suppose that for every $n$ the two sequences
\begin{equation}\label{eq:splittings}
\begin{split}
    0 &\longrightarrow Z^n \longrightarrow E^n
           \xrightarrow{\delta} B^{n+1} \longrightarrow 0,\\
    0 &\longrightarrow B^n \longrightarrow Z^n
           \longrightarrow H^n \longrightarrow 0
\end{split}
\end{equation}
split over $R$. Then $\nabla^n$ induces a flat connection
$\nabla_H^n$ on $H^n$. Moreover, $E$ has a finite filtration by
cohesive modules $F_nE$ such that in $\ho\po_A$ we have
\[
    F_nE/F_{n-1}E \cong (H^n,\nabla_H^n)[-n].
\]
\end{prop}

\begin{proof}
The splittings imply that the modules in \eqref{eq:splittings} are
finitely generated projective and the sequences stay exact after
tensoring with $A^r$ for any $r$. Hence \eqref{eq:horizontal}
implies that $\nabla^n$ preserves $Z^n$ and $B^n$. In particular
it induces a connection on $H^n$.

Define a graded submodule of $E^\bt$ by
\[
    (F_nE)^i=
    \begin{cases}
        E^i,&i<n,\\
        Z^n,&i=n,\\
        0,&i>n.
    \end{cases}
\]
To check that it defines a cohesive module, observe that $\delta$
takes $E^{n-1}$ into $Z^n$ and vanishes on $Z^n$. The component
$\EE^1$ preserves the top cycles, and $\EE^r$ lowers coefficient
degree for $r\geq 2$. By the Leibniz rule the submodule
$(F_nE)^\bt\otimes_R A^\bt$ is therefore preserved by $\EE$.

Let $G_n=F_nE/F_{n-1}E$. Its coefficient complex is concentrated
in degrees $n-1$ and $n$. Consider the projection in the diagram
\begin{equation}\label{eq:projection}
\begin{tikzcd}[column sep=large]
    E^{n-1}/Z^{n-1} \arrow[r,"\delta"] \arrow[d] &
         Z^n \arrow[d,two heads]\\
    0 \arrow[r] & H^n .
\end{tikzcd}
\end{equation}
The kernel complex of the vertical map consists of
$E^{n-1}/Z^{n-1}$ in degree $n-1$ and $B^n$ in degree $n$.
These two modules together are preserved by $\EE$ after extension
of scalars. Indeed the form degree zero part maps the first
isomorphically onto the second, the connection preserves $B^n$,
and the remaining components lower coefficient degree.

It follows that $\EE$ descends to a square-zero operator on the
bottom row of \eqref{eq:projection} tensored with $A^\bt$.
Only its one-form component survives on $H^n$. Moving $H^n$ from
degree $n$ to degree zero multiplies the operator by $(-1)^n$.
Thus the induced connection is precisely
\[
    \nabla_H^n[e]=(-1)^n[\EE^1(e)],\qquad e\in Z^n,
\]
and it is flat. The projection in \eqref{eq:projection} is now a
closed morphism from $G_n$ to $(H^n,\nabla_H^n)[-n]$ and a
quasi-isomorphism on coefficient complexes. Lemma~\ref{lem:homotopy}
proves the required isomorphism. Boundedness of $E^\bt$ makes the
filtration finite.
\end{proof}

\begin{cor}\label{cor:euler}
Under the hypotheses of Proposition~\ref{prop:truncation} we have
\begin{equation}\label{eq:euler}
    [E]=\sum_n(-1)^n[H^n(E^\bt,\EE^0),\nabla_H^n]
    \qquad\text{in }K_0(\ho\po_A).
\end{equation}
\end{cor}

\begin{proof}
The inclusions $F_{n-1}E\to F_nE$ split on the underlying graded
modules by \eqref{eq:splittings}. Apply Corollary~\ref{cor:exact}
and use $[P[1]]=-[P]$ in the Grothendieck group.
\end{proof}

\subsection{Simple flat connections}

Recall that an object of $\CF_A$ consists of a finitely generated
projective right $R$-module $V$ and a map $\nabla\colon V\to V\otimes_R A^1$
such that
\[
    \nabla(va)=\nabla(v)a+v\otimes da,\qquad a\in R.
\]
We require that the extension of $\nabla$ to $V\otimes_R A^\bt$
have square zero. The morphisms in $\CF_A$ are the {\it horizontal}
maps, i.e., the $R$-linear maps $f\colon V\to W$ satisfying
$\nabla_W f=(f\otimes 1)\nabla_V$.

\begin{proof}[Proof of Theorem~\ref{thm:flat}]
Suppose $R$ is finite dimensional and semisimple. For a horizontal
map $f$, the kernel, image and cokernel are finitely generated
projective over $R$. As the corresponding sequences split over $R$,
tensoring with $A^r$ preserves them. The horizontality of $f$
gives induced connections on these modules. Flatness follows by
restriction and passage to the quotient. Thus $\CF_A$ is abelian.
Every strictly increasing chain of subobjects of $V$ has length
bounded by $\dim_\C V$. The same holds for decreasing chains.
It follows that $\CF_A$ is of finite length.

The endomorphism algebra of a simple object is a finite-dimensional
division algebra over $\C$, hence is $\C$. For objects $V,W$ of
$\CF_A$, regarded as cohesive modules, the morphism complex has
terms
\[
    \HOM^j_{\po_A}(V,W)=\Hom_R(V,W\otimes_R A^j).
\]
It vanishes for $j<0$. Its zeroth cohomology consists of the
horizontal maps from $V$ to $W$. Thus a set of representatives
$I_A$ for the simple objects satisfies the conditions on morphisms
in Proposition~\ref{prop:generators}.

It remains to check generation. The sequences
\eqref{eq:splittings} split for every cohesive module. By
Proposition~\ref{prop:truncation} and Corollary~\ref{cor:exact},
the objects of $\CF_A$ generate $\ho\po_A$ as a triangulated
category. Every short exact sequence in $\CF_A$ is split over $R$,
so a composition series gives triangles expressing each flat
connection in terms of the simple ones. This proves generation by
$I_A$ and Proposition~\ref{prop:generators} gives the equivalence
of spectra.

Finally, the same triangles give a surjection
$K_0(\CF_A)\to K_0(\ho\po_A)$. Composing with the map to the
Grothendieck group of the perfect completion and the comparison to
topological $K$-theory, we get
\[
    K_0(\CF_A)\longrightarrow K_0(\ho\po_A)
      \longrightarrow \Kalg_0(\po_A)
      \longrightarrow \Ktop_0(\po_A).
\]
By Jordan--H\"older the first group is free on $I_A$. By
Remark~\ref{rem:classes} the last two groups have the same basis
and the composite takes each basis element to itself. This proves
the isomorphisms.
\end{proof}

\begin{rem}\label{rem:coefficients}
The two signs in \eqref{eq:euler} have different origins. The
connection on $H^n$ comes from $(-1)^n\EE^1$, while the sign of
its class comes from the shift $[-n]$. Under $q$ a simple class
$[S]$ maps to the class in $\Ktop_0(R)$ of the underlying
projective $R$-module.
\end{rem}

\section{Cohesive modules over a point}\label{sec:point}

In this section we assume that $A^0=\C$. For example, $A$ can be
the Chevalley--Eilenberg algebra of a Lie algebra. The trivial
connection on $\C$ gives an object $\mathbf 1$ of $\CF_A$.
We choose $\mathbf 1$ as the representative of its isomorphism
class in $I_A$.

\begin{cor}\label{cor:criterion}
Under the equivalence $\Ktop(A)\simeq KU$ given by the unit
$\C\to A$, the maps in \eqref{eq:comparison} are
\[
    KU\ \xrightarrow{u}\ \bigvee_{S\in I_A} KU\
       \xrightarrow{q}\ KU.
\]
Here $u$ is the inclusion of the summand corresponding to $\mathbf 1$
and $q$ on the $S$ summand is multiplication by $\dim_\C S$.
The following conditions are equivalent.
\begin{enumerate}
    \item The map $u$ is an equivalence.
    \item The map $q$ is an equivalence.
    \item Every finite-dimensional flat connection has a filtration
          by flat submodules with successive quotients isomorphic
          to $\mathbf 1$.
\end{enumerate}
In the first two conditions it suffices to ask for an isomorphism
on $\pi_0$.
\end{cor}

\begin{proof}
Since $H^0(A)=\C$, Lemma~\ref{lem:scalar} applies to the unit.
The composite of the unit with the functor $A\to\po_A$ selects
the object $\mathbf 1$. On the $S$ summand, the functor defining
$q$ sends $W$ to $W\otimes_\C S$ as a complex of vector spaces.
The assertion about $q$ follows by additivity.

If $S$ is a simple object distinct from $\mathbf 1$, then $[S]$
lies outside the image of $u$ on $\pi_0$ and
$[S]-(\dim_\C S)[\mathbf 1]$ is a nonzero element of the kernel
of $q$ on $\pi_0$. When $\mathbf 1$ is the only simple object, both
maps are equivalences. The last condition is precisely this assertion
about simple objects, since $\CF_A$ has finite length.
\end{proof}

\subsection{An algebra associated to the flatness equation}

Suppose $W=A^1$ is finite dimensional. Consider the two linear maps
\[
    d_1\colon W\longrightarrow A^2,\qquad
    \mu\colon W\otimes_\C W\longrightarrow A^2
\]
given by the differential and multiplication. We associate to $A$
the ordinary associative algebra
\begin{equation}\label{eq:UA}
    U_A=T_\C(W^\vee)\big/
       \big\langle d_1^\vee\ell+\mu^\vee\ell
                   \ \big|\ \ell\in(A^2)^\vee\big\rangle .
\end{equation}
Here $T_\C$ denotes the tensor algebra. The two terms of the
relation have tensor degrees one and two, respectively.

\begin{prop}\label{prop:UA}
There is an equivalence of abelian categories between $\CF_A$ and
the category $\rep^{\mathrm{fd}}_\C(U_A)$ of finite-dimensional
left $U_A$-modules. In particular,
\[
    \Ktop_0(\po_A)\cong K_0\bigl(\rep^{\mathrm{fd}}_\C(U_A)\bigr).
\]
\end{prop}

\begin{proof}
Let $a_1,\ldots,a_s$ be a basis of $W$. A connection on a vector
space $V$ is of the form
\[
    \nabla(v)=\sum_i X_i(v)\otimes a_i,\qquad X_i\in\End_\C(V).
\]
Extending $\nabla$ by the Leibniz rule and applying it a second
time gives the flatness equation
\begin{equation}\label{eq:flatness}
    \sum_i X_i\otimes da_i+
    \sum_{i,j} X_iX_j\otimes a_i a_j=0
    \quad\text{in }\End_\C(V)\otimes_\C A^2.
\end{equation}
In the second sum, $X_iX_j(v)=X_i(X_j(v))$. Pairing with
$\ell\in(A^2)^\vee$ gives exactly the relation in \eqref{eq:UA}
for the left action of $a_i^\vee$ by $X_i$. Conversely these
relations imply \eqref{eq:flatness}, since the linear functionals
separate points of $A^2$. Horizontal maps are precisely the
intertwining maps. The last assertion follows from
Theorem~\ref{thm:flat}.
\end{proof}

For a connected commutative dga the description of flat connections
in terms of the holonomy Lie algebra uses these same two maps
\cite[Lemma~4.1 and Proposition~4.5]{MPPS17}. The associative
presentation \eqref{eq:UA} also allows a degree one element to
have nonzero square, as in the following example.

\begin{example}\label{ex:idempotent}
Let $A=\C[x]/(x^3)$ with $|x|=1$ and $dx=-x^2$, as in the
introduction. By the graded Leibniz rule,
\[
    d(x^2)=(dx)x-x\,dx=0.
\]
The augmentation ideal is the acyclic complex
$\C x\xrightarrow{d}\C x^2$ in degrees one and two. In particular
$A\to\C$ is a quasi-isomorphism. On the other hand a connection
$\nabla(v)=X(v)\otimes x$ is flat if and only if $X^2=X$. Thus
\[
    U_A=\C[t]/(t^2-t)\cong\C\times\C.
\]
Write $L_a$ for the line on which $t$ acts by $a$, where $a=0,1$.
Every object of $\CF_A$ splits into its zero and one eigenspaces.
By Theorem~\ref{thm:flat},
\[
    \Ktop(\po_A)\simeq KU\oplus KU.
\]
Since $\mathbf 1=L_0$ and both lines have dimension one,
Corollary~\ref{cor:criterion} gives the two maps in the introduction.
The same calculation holds for algebraic $K_0$. Indeed the
augmentation identifies $\Kalg_0(A)$ with $\Z$, and
Remark~\ref{rem:classes} identifies $\Kalg_0(\po_A)$ with the free
abelian group on $[L_0]$ and $[L_1]$.

It is instructive to compute all the morphisms between these two
lines. A morphism of degree $j$ is determined by its value at $1$,
which belongs to $A^j$. In the bases $1,x,x^2$ we have
\[
    \HOM_{\po_A}(L_a,L_b)=
    \left(\C \xrightarrow{\ b-a\ } \C
              \xrightarrow{\ a+b-1\ } \C\right).
\]
Indeed, the differential takes $1$ to $(b-a)x$ and $x$ to
$bx^2+dx+ax^2$. When $a=b$ the cohomology is a line in degree
zero. When $a\ne b$ it is a line in degree two. Thus there are
morphisms between the two different lines in the homotopy category
after a shift, even though they give independent $K$-theory
summands.
\end{example}

\begin{example}[An exterior algebra]\label{ex:exterior}
Let $A=\Lambda_\C(\epsilon)$, with $|\epsilon|=1$ and $d=0$.
Now $A^2=0$, so $U_A=\C[t]$. The simple objects are the lines
$L_\lambda$, $\lambda\in\C$, with $\EE_\lambda(1)=\lambda\epsilon$.
Consequently
\[
    \Ktop(\po_A)\simeq\bigvee_{\lambda\in\C} KU.
\]
For $\lambda\ne 0$ the total complex of the twisted module
$L_\lambda$ is acyclic, since its differential is multiplication
by $\lambda$ from $\C$ to $\C\epsilon$. Its coefficient complex
is a line in degree zero. These twisted modules also occur as
compact generators in \cite[Example~3.12]{GL21}.
\end{example}

\begin{rem}\label{rem:families}
One might try to relate the classes of $L_0$ and $L_1$ in
Example~\ref{ex:exterior} by the family of connections $z\epsilon$
over the affine line. Let us look at the effect of scalar extension
in Blanc's definition. Put $T=\C[z]$. Every object in
$\perf(\po_A\otimes_\C T)$ belongs to the thick subcategory
generated by a finite collection
\[
    L_{\lambda_1}\otimes_\C T,\ldots,L_{\lambda_r}\otimes_\C T.
\]
Indeed the constant objects generate by the proof of
Theorem~\ref{thm:flat}, and forming a perfect object uses only
finitely many of them. The same list of labels therefore suffices
to generate every specialization of that object.

The family $z\epsilon$ specializes at $z=c$ to $L_c$. For
$c\notin\{\lambda_1,\ldots,\lambda_r\}$ the complexes
\[
    \HOM_{\po_A}(L_c,L_{\lambda_i})=
       \left(\C\xrightarrow{\ \lambda_i-c\ }\C\right)
\]
are acyclic. Thus all shifted maps from $L_c$ into the thick
subcategory generated by this list vanish, whereas the identity
of $L_c$ survives. Hence no object of the above perfect category
has these specializations. This explains the appearance of a
separate summand for each $\lambda$ in the topological realization.
\end{rem}

\begin{example}[Lie algebra cochains]\label{ex:lie}
Let $\g$ be a finite-dimensional complex Lie algebra. For the
Chevalley--Eilenberg algebra $\CE(\g)=(\Lambda^\bt\g^\vee,d)$
we have
\[
    d\alpha(v,w)=-\alpha([v,w]),\qquad \alpha\in\g^\vee.
\]
A connection on $V$ amounts to a linear map
$v\mapsto X_v$ from $\g$ to $\End_\C(V)$. Evaluating
\eqref{eq:flatness} on $v,w$ gives
\[
    -X_{[v,w]}+X_vX_w-X_wX_v=0.
\]
Hence $\CF_{\CE(\g)}$ is the category of finite-dimensional
representations of $\g$, in agreement with
\cite[Example~4.4]{MPPS17}. The same calculation holds for
$A=\CE(\g)/\CE^{\geq 3}(\g)$, since the quotient preserves the
differential and the multiplication in \eqref{eq:flatness}.

Take $\g=\mathfrak{sl}_2(\C)$ and use this quotient. The bracket
$\Lambda^2\g\to\g$ is surjective between three-dimensional vector
spaces. Its negative dual $d\colon A^1\to A^2$ is therefore an
isomorphism. Thus $A$ is a graded commutative dga quasi-isomorphic
to $\C$, while
\[
    \Ktop_0(\po_A)\cong K_0\bigl(\rep_\C^{\mathrm{fd}}(\g)\bigr).
\]
Already the trivial and the standard representations give two
independent classes. For a related comparison involving the full
cochain algebra of $\mathfrak{sl}_2$ and locally finite modules,
see \cite[Example~4.3]{CLST26}.
\end{example}

\section{The de Rham and Dolbeault algebras}\label{sec:geometry}

We now prove Theorem~\ref{thm:geometry}. The geometric motivation
for the two calculations comes from the higher Riemann--Hilbert
correspondence of Block and Smith for $\infty$-local systems
\cite{BS14} and Block's description of complexes of sheaves with
coherent cohomology \cite{Blo05}. For the interpretation of these
examples in terms of twisted modules see \cite[Example~3.13]{GL21}.

\subsection{The de Rham algebra}

Let $M$ be a closed connected smooth manifold and let
$A=A_{\dr}(M)$. We identify finitely generated projective modules
over $R=C^\infty(M;\C)$ with smooth complex vector bundles on $M$.
Indeed the image of a smooth idempotent matrix is a smooth subbundle
of a trivial bundle. Conversely a finite trivializing cover and a
partition of unity give a surjection from a finite-rank trivial
bundle onto any vector bundle. A metric gives a splitting. This
identification also takes $E^i\otimes_R\Omega^r(M;\C)$ to the
space of $r$-forms with values in the corresponding bundle, by
applying the same idempotent to a free module.

\begin{proof}[Proof of the de Rham assertion of Theorem~\ref{thm:geometry}]
Let $E=(E^\bt,\EE)$ be a cohesive module. By
\eqref{eq:horizontal} the bundle map $\delta\colon E^i\to E^{i+1}$
intertwines the connections $\nabla^i$ and $\nabla^{i+1}$. For
a path $\gamma$ from $x$ to $y$ denote the parallel transport of
$\nabla^i$ along $\gamma$ by $P^i_\gamma$. We have a commutative
diagram
\[
\begin{tikzcd}[column sep=large]
    E_x^i \arrow[r,"\delta_x"] \arrow[d,"P^i_\gamma"'] &
    E_x^{i+1} \arrow[d,"P^{i+1}_\gamma"] \\
    E_y^i \arrow[r,"\delta_y"'] & E_y^{i+1}.
\end{tikzcd}
\]
The vertical arrows are isomorphisms. Thus $\delta$ has constant
rank, even when the individual connections have curvature. The
cycles and boundaries are smooth subbundles and their quotients
are smooth vector bundles. Choosing metrics splits both sequences
in \eqref{eq:splittings}. Proposition~\ref{prop:truncation} applies
and shows that $\ho\po_A$ is generated by flat vector bundles.

The same constant-rank argument for horizontal maps shows that the
category of flat vector bundles is abelian. It is of finite length
by induction on rank. A horizontal map is determined by its value
at $p$, so the space of horizontal endomorphisms is finite
dimensional. In particular a simple flat bundle has endomorphism
algebra $\C$. Every short exact sequence of flat bundles splits
as a sequence of smooth bundles and hence gives a triangle by
Corollary~\ref{cor:exact}. As in the proof of
Theorem~\ref{thm:flat}, we may apply Proposition~\ref{prop:generators}
to the simple flat bundles.

Taking holonomy at $p$ identifies flat bundles with finite-dimensional
representations of $\pi_1(M,p)$. An inverse assigns to a
representation $V$ the bundle associated to the universal covering
of $M$ with fiber $V$ and the connection induced by the trivial
connection upstairs. This gives the first equivalence of
Theorem~\ref{thm:geometry}.
\end{proof}

In particular, for the de Rham algebra we obtain
\[
    \Ktop_0(\po_A)\cong
        K_0\bigl(\rep_\C^{\mathrm{fd}}(\pi_1(M,p))\bigr).
\]
For example, when $M=S^1$, a representation is a vector space
together with an invertible endomorphism. A Jordan block of size
$r$ with eigenvalue $\lambda$ has class $r$ times the class of
the line of holonomy $\lambda$, by its filtration by invariant
subspaces.

\subsection{The Dolbeault algebra}

Let $X$ be a smooth projective variety over $\C$ and write
$Y=X^{\mathrm{an}}$. We put $A=A_{\delb}(X)$. In this case
the coefficient differential of a cohesive module can have
jumping rank. For example, multiplication by a section of
$\CO_{\CP^1}(1)$ vanishing at one point defines a two-term
complex of holomorphic bundles of this kind.

\begin{proof}[Proof of the Dolbeault assertion of Theorem~\ref{thm:geometry}]
The analytification $Y$ of a smooth projective variety is a compact
complex manifold. Block's theorem \cite[Theorem~4.1.3]{Blo05}
gives an equivalence of triangulated categories
\begin{equation}\label{eq:block}
    \ho\po_A \simeq D^b_{\coh}(Y).
\end{equation}
Here the right-hand side is the bounded derived category of
complexes of $\CO_Y$-modules with coherent cohomology.

We recall why analytification gives an equivalence
\[
    \ho\perf(X) \xrightarrow{\ \sim\ } D^b_{\coh}(Y).
\]
On the smooth projective variety $X$ every coherent sheaf has a
finite resolution by locally free sheaves of finite rank.
Analytification is exact. For algebraic vector bundles $V,W$,
cohomology comparison gives
\[
    H^j(X,V^\vee\otimes W)\xrightarrow{\ \sim\ }
       H^j(Y,(V^{\mathrm{an}})^\vee\otimes W^{\mathrm{an}})
\]
by \cite[Proposition~10 and Theorem~1]{Ser56}. Thus we have full
faithfulness on vector bundles and their shifts, hence on their
triangulated closure. By \cite[Theorems~2 and~3]{Ser56} every
coherent analytic sheaf on $Y$ is the analytification of a
coherent algebraic sheaf. The truncation triangles of a complex
with bounded coherent cohomology now give essential surjectivity.

To apply topological $K$-theory we need a comparison of the dg
enhancements. By \eqref{eq:block} and the preceding equivalence,
$\po_A$ is a dg enhancement of the triangulated category of
perfect complexes on $X$. The uniqueness theorem of Lunts and
Orlov \cite[Definition~2.2 and Theorem~2.12]{LO10} applies since
$X$ is quasi-projective over a field. It gives a quasi-functor
between the two enhancements inducing an equivalence on $H^0$.
In a pretriangulated dg category $\CC$ we have
\[
    H^j\HOM_{\CC}(P,Q)=\Hom_{\ho\CC}(P,Q[j]),\qquad j\in\Z.
\]
Thus the quasi-functor induces isomorphisms on the cohomology of
the morphism complexes in every degree and gives a quasi-equivalence.

Morita invariance and Blanc's comparison for separated complex
schemes of finite type \cite[Proposition~4.32]{Bla16} give
\[
    \Ktop(\po_A)\simeq\Ktop(\perf(X))
          \simeq F(\Sigma^\infty Y_+,KU).
\]
This proves the second assertion.
\end{proof}

\begin{cor}\label{cor:dolbeault}
For the Dolbeault algebra $A=A_{\delb}(X)$ of a smooth projective
complex variety we have
\[
    \Ktop_j(\po_A)\cong KU^{-j}(X^{\mathrm{an}}),\qquad
    \Ktop_0(\po_A)\cong\Kalg_0(A^0).
\]
\end{cor}

\begin{proof}
The first isomorphism follows by taking $\pi_j$ of the function
spectrum. In degree zero $KU^0(Y)$ is the Grothendieck group of
continuous complex vector bundles on $Y$. Passing from smooth
bundles to continuous bundles gives a bijection on isomorphism
classes, compatible with direct sum. One can apply
\cite[Corollary~II.13]{MW09} to the frame bundles for
$\mathrm{GL}_n(\C)$ on each connected component. The smooth
Serre--Swan correspondence then identifies this group with
$\Kalg_0(C^\infty(Y;\C))$.
\end{proof}

\begin{rem}
The second isomorphism in Corollary~\ref{cor:dolbeault} is an
isomorphism of groups obtained through $KU^0(Y)$. The coefficient
map $q$ in \eqref{eq:comparison} has target $\Ktop(A^0)$, where
$A^0$ is regarded as an ordinary complex algebra in Blanc's
construction.
\end{rem}

\subsection{The two-sphere}

Let us return to the example in the introduction. The two dga's
$A_{\dr}(S^2)$ and $A_{\delb}(\CP^1)$ have the same degree zero
algebra $C^\infty(S^2;\C)$. Moreover, in both cases $H^0(A)=\C$,
since the locally constant functions on $S^2$ and the holomorphic
functions on $\CP^1$ are constant. Thus Lemma~\ref{lem:scalar}
gives $\Ktop(A)\simeq KU$ for both dga's.

Every flat complex vector bundle on $S^2$ is trivial as a flat
bundle. The only simple one is the trivial line. On the other
hand, the stable splitting of $S^2_+$ and Bott periodicity give
\[
    F(\Sigma^\infty S^2_+,KU)
        \simeq KU\oplus\Sigma^{-2}KU
        \simeq KU\oplus KU.
\]
We therefore obtain
\[
    \Ktop_0(\po_{A_{\dr}(S^2)})\cong\Z,\qquad
    \Ktop_0(\po_{A_{\delb}(\CP^1)})\cong\Z\oplus\Z.
\]
In $KU^0(S^2)$ itself, the two coordinates are given by the rank
and the first Chern number. Indeed the underlying topological line
bundle of $\CO_{\CP^1}(1)$ has first Chern number one. Subtracting
the trivial line gives a class of rank zero and Chern number one.
Since $\widetilde{KU}^0(S^2)\cong\Z$, this class generates the
reduced group.


\begin{thebibliography}{M\u{a}c+17}
\raggedright

\bibitem[AGH19]{AGH19}
Benjamin Antieau, David Gepner, and Jeremiah Heller.
{K}-theoretic obstructions to bounded {$t$}-structures.
\emph{Inventiones Mathematicae} \textbf{216} (2019), no.~1, 241--300.
\href{https://doi.org/10.1007/s00222-018-00847-0}{doi:10.1007/s00222-018-00847-0}.
\href{https://arxiv.org/abs/1610.07207v4}{arXiv:1610.07207v4}.

\bibitem[BGT13]{BGT13}
Andrew J. Blumberg, David Gepner, and Gon\c{c}alo Tabuada.
A universal characterization of higher algebraic {K}-theory.
\emph{Geometry \& Topology} \textbf{17} (2013), no.~2, 733--838.
\href{https://doi.org/10.2140/gt.2013.17.733}{doi:10.2140/gt.2013.17.733}.
\href{https://arxiv.org/abs/1001.2282v4}{arXiv:1001.2282v4}.

\bibitem[BL23]{BurklundLevy23}
Robert Burklund and Ishan Levy.
On the {K}-theory of regular coconnective rings.
\emph{Selecta Mathematica (New Series)} \textbf{29} (2023), no.~2, article~28.
\href{https://doi.org/10.1007/s00029-023-00833-2}{doi:10.1007/s00029-023-00833-2}.
\href{https://arxiv.org/abs/2112.14723v1}{arXiv:2112.14723v1}.

\bibitem[Bla16]{Bla16}
Anthony Blanc.
Topological {K}-theory of complex noncommutative spaces.
\emph{Compositio Mathematica} \textbf{152} (2016), no.~3, 489--555.
\href{https://doi.org/10.1112/S0010437X15007617}{doi:10.1112/S0010437X15007617}.
\href{https://arxiv.org/abs/1211.7360v4}{arXiv:1211.7360v4}.

\bibitem[Blo10]{Blo05}
Jonathan Block.
Duality and equivalence of module categories in noncommutative geometry.
In \emph{A Celebration of the Mathematical Legacy of Raoul Bott}, CRM
Proceedings and Lecture Notes, vol.~50, American Mathematical Society,
Providence, RI, 2010, pp.~311--339.
\href{https://doi.org/10.1090/crmp/050/24}{doi:10.1090/crmp/050/24}.
\href{https://arxiv.org/abs/math/0509284v2}{arXiv:math/0509284v2}.

\bibitem[BS14]{BS14}
Jonathan Block and Aaron M. Smith.
The higher {Riemann--Hilbert} correspondence.
\emph{Advances in Mathematics} \textbf{252} (2014), 382--405.
\href{https://doi.org/10.1016/j.aim.2013.11.001}{doi:10.1016/j.aim.2013.11.001}.
\href{https://arxiv.org/abs/0908.2843v5}{arXiv:0908.2843v5}.

\bibitem[CHL21]{CHL21}
Joseph Chuang, Julian Holstein, and Andrey Lazarev.
{Maurer--Cartan} moduli and theorems of {Riemann--Hilbert} type.
\emph{Applied Categorical Structures} \textbf{29} (2021), no.~4, 685--728.
\href{https://doi.org/10.1007/s10485-021-09631-3}{doi:10.1007/s10485-021-09631-3}.
\href{https://arxiv.org/abs/1802.02549v3}{arXiv:1802.02549v3}.

\bibitem[Chu+26]{CLST26}
Joseph Chuang, Andrey Lazarev, Yunhe Sheng, and Rong Tang.
Cohomology of {Lie} coalgebras.
\emph{Journal of Noncommutative Geometry} (2026), published online.
\href{https://doi.org/10.4171/JNCG/653}{doi:10.4171/JNCG/653}.
\href{https://arxiv.org/abs/2411.02884v1}{arXiv:2411.02884v1}.

\bibitem[Coh16]{Coh16}
Lee Cohn.
\emph{Differential graded categories are {$k$}-linear stable
{$\infty$}-categories}. 2016.
\href{https://arxiv.org/abs/1308.2587v2}{arXiv:1308.2587v2}.

\bibitem[GL21]{GL21}
Ai Guan and Andrey Lazarev.
Koszul duality for compactly generated derived categories of second kind.
\emph{Journal of Noncommutative Geometry} \textbf{15} (2021), no.~4,
1355--1371.
\href{https://doi.org/10.4171/JNCG/438}{doi:10.4171/JNCG/438}.
\href{https://arxiv.org/abs/1909.11399v3}{arXiv:1909.11399v3}.

\bibitem[Gua+26]{GHLR26}
Ai Guan, Julian Holstein, Andrey Lazarev, and K. Rasmussen.
\emph{Hochschild cohomology of the second kind: {Koszul} duality and {Morita}
invariance}. 2026.
\href{https://arxiv.org/abs/2312.16645v5}{arXiv:2312.16645v5}.

\bibitem[Kel07]{Kel06}
Bernhard Keller.
On differential graded categories.
In \emph{Proceedings of the International Congress of Mathematicians, Madrid
2006}, vol.~II, European Mathematical Society, Z\"{u}rich, 2007, pp.~151--190.
\href{https://doi.org/10.4171/022-2/8}{doi:10.4171/022-2/8}.
\href{https://arxiv.org/abs/math/0601185v5}{arXiv:math/0601185v5}.

\bibitem[LO10]{LO10}
Valery A. Lunts and Dmitri O. Orlov.
Uniqueness of enhancement for triangulated categories.
\emph{Journal of the American Mathematical Society} \textbf{23} (2010), no.~3,
853--908.
\href{https://doi.org/10.1090/S0894-0347-10-00664-8}{doi:10.1090/S0894-0347-10-00664-8}.
\href{https://arxiv.org/abs/0908.4187v5}{arXiv:0908.4187v5}.

\bibitem[M\u{a}c+17]{MPPS17}
Daniela Anca M\u{a}cinic, \c{S}tefan Papadima, Clement Radu Popescu, and Alexander I.
Suciu.
Flat connections and resonance varieties: From rank one to higher ranks.
\emph{Transactions of the American Mathematical Society} \textbf{369} (2017),
no.~2, 1309--1343.
\href{https://doi.org/10.1090/tran/6799}{doi:10.1090/tran/6799}.
\href{https://arxiv.org/abs/1312.1439v3}{arXiv:1312.1439v3}.

\bibitem[MW09]{MW09}
Christoph M\"{u}ller and Christoph Wockel.
Equivalences of smooth and continuous principal bundles with
infinite-dimensional structure group.
\emph{Advances in Geometry} \textbf{9} (2009), no.~4, 605--626.
\href{https://doi.org/10.1515/ADVGEOM.2009.032}{doi:10.1515/ADVGEOM.2009.032}.
\href{https://arxiv.org/abs/math/0604142v3}{arXiv:math/0604142v3}.

\bibitem[Ser56]{Ser56}
Jean-Pierre Serre.
G\'{e}om\'{e}trie alg\'{e}brique et g\'{e}om\'{e}trie analytique.
\emph{Annales de l'Institut Fourier} \textbf{6} (1956), 1--42.
\href{https://doi.org/10.5802/aif.59}{doi:10.5802/aif.59}.

\bibitem[Wei26]{Wei26}
Chunhui Wei.
\emph{Algebraic and semi-topological {Quillen--Lichtenbaum} comparisons for
singular schemes}. 2026.
\href{https://arxiv.org/abs/2604.27373v2}{arXiv:2604.27373v2}.

\end{thebibliography}
\end{document}